\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Convexity in the initial density fails for majority dynamics}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\file}[1]{\texttt{#1}}

\title[Convexity fails for majority dynamics]{Convexity in the initial density fails for majority dynamics}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{60K35, 82C20, 91D30}
\keywords{majority dynamics, median process, opinion dynamics, zero-temperature Glauber dynamics, counterexample}

\begin{document}

\begin{abstract}
In majority dynamics every vertex of a graph has the opinion $0$ or $1$, and when its Poisson clock rings, it takes the
majority opinion of its neighbors. In the median process the opinions are numbers in $[0,1]$, at first independent and
uniform, and a ringing vertex takes the median of the opinions of its neighbors. Amir, Baldasso and Beilin conjectured
that on every graph and at every time the opinion of a vertex in the median process has a density that is non-decreasing on
$[0,1/2]$. Equivalently, the probability of the opinion $1$ in majority dynamics is a convex function of the initial
density $p\in[0,1/2]$. They proved this for complete graphs and for the integers. We show that it is false in general. We
give an explicit finite connected graph on which it fails at all times $t\ge60$, and for every $t>0$ a finite graph on
which it fails at time $t$. The first graph can be joined to any connected graph of bounded degree, so there are infinite
counterexamples as well. All degrees in the finite graphs are odd, so the rule for ties plays no role. The reason is a
threshold: a vertex follows two leaders only if a crowd of other vertices has enough ones, and this changes abruptly at
$p=1/3$. For vertex-transitive graphs the conjecture stays open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Two processes}

Let $G$ be a locally finite graph. The \emph{pool} of a vertex $v$ is the set of its neighbors if the degree of $v$ is odd,
and the set of its neighbors together with $v$ itself if the degree is even. So every pool has an odd number of elements.
Every vertex has a clock. The clocks ring at the times of independent Poisson processes of rate $1$.

In \emph{majority dynamics} with density $p\in[0,1]$ the vertices have opinions in $\{0,1\}$. At time $0$ the opinions are
independent, and each of them is $1$ with probability $p$. When the clock of $v$ rings, $v$ takes the opinion that has the
majority in its pool. In the \emph{median process} the opinions are numbers in $[0,1]$. At time $0$ they are independent and
uniformly distributed on $[0,1]$, and when the clock of $v$ rings, $v$ takes the median of the opinions in its pool. We
write $\xi^p_t(v)$ and $\eta_t(v)$ for the opinion of $v$ at time $t$ in the first and in the second process. Damron and Sen
\cite{DS} introduced the median process on the $3$-regular tree. Amir, Baldasso and Beilin \cite{ABB} studied it on general
graphs and showed that it is well defined if the degrees are bounded \cite[Proposition 2.1]{ABB}.

For example, let $G$ be a star with center $h$ and three leaves. Let $h$ start with the opinion $0.6$ and the leaves with
$0.1$, $0.4$ and $0.9$. If $h$ rings first, it takes the median $0.4$ of the leaves. A ringing leaf copies $h$, and $h$ keeps
the opinion $0.4$ from now on, so in the end all opinions are $0.4$. If the leaf with the opinion $0.1$ rings first, it takes the
opinion $0.6$. Then the median of the leaves is $0.6$ too, $h$ keeps its opinion, and in the end all opinions are $0.6$.

\begin{proposition}[{\cite[Proposition 2.2]{ABB}}]\label{prop:relation}
Let $p\in[0,1]$. Write $1$ for every opinion of the median process that is at most $p$, and $0$ for every other opinion. The
result is majority dynamics with density $p$.
\end{proposition}

The reason is that the median of an odd number of numbers is at most $p$ if and only if more than half of the numbers are at
most $p$. For $p=1/2$ the example above becomes a star in which $h$ starts with $0$ and the leaves start with $1$, $1$ and
$0$. In the first case $h$ changes to $1$, and in the end all opinions are $1$. In the second case one of the leaves changes to
$0$, and in the end all opinions are $0$.

We fix a vertex $x$ and put
\begin{equation}\label{eq:F}
  F_t(p)=\PP[\xi^p_t(x)=1]=\PP[\eta_t(x)\le p].
\end{equation}
So $F_t$ is the distribution function of $\eta_t(x)$. The opinion $\eta_t(x)$ is one of the initial opinions, and therefore it
has a density \cite[Section 3]{ABB}. If we exchange the opinions $0$ and $1$ at time $0$ and keep the clocks, then the opinions
are exchanged at all times, because the pools have odd size. Hence
\begin{equation}\label{eq:symmetry}
  F_t(1-p)=1-F_t(p),\qquad\text{in particular}\qquad F_t(1/2)=1/2,
\end{equation}
and the density of $\eta_t(x)$ is symmetric around $1/2$.

\subsection{The conjecture}

\begin{conjecture}[Amir, Baldasso and Beilin {\cite[Conjectures 3.7 and 3.8]{ABB}}, {\cite[Conjecture 2]{Amir}}]\label{conj:ABB}
Let $x$ be a vertex of a graph $G$ and let $t\ge0$. Then the density of $\eta_t(x)$ is non-decreasing on $[0,1/2]$.
Equivalently, the function $F_t$ is convex on $[0,1/2]$.
\end{conjecture}

The idea behind the conjecture is that the dynamics moves the opinions towards the center $1/2$. The graphs in \cite{ABB} are
locally finite, and finite graphs are included. The report \cite[p.~173]{Amir} states the conjecture for all graphs, all
vertices and all times. The authors proved it for complete graphs and for the integers \cite[Propositions 3.10 and 3.11]{ABB}.
One of its consequences holds for all graphs: since $F_t(0)=0$ and $F_t(1/2)=1/2$, convexity would imply $F_t(p)\le p$ for
$p\le1/2$, and this follows from a general fact about Boolean functions due to Mossel, Neeman and Tamuz \cite{MNT}, see
\cite[Proposition 3.3]{ABB}. On the other hand, the authors quote an example of Lehner \cite[Example 3.9]{ABB}: the
probability that an odd monotone function of independent random bits is $1$ need not be convex on $[0,1/2]$. So a proof would
have to use the dynamics. In \cite[Section 5]{ABB} they expect the same for the version in which a vertex of even degree breaks
ties with a fair coin. In terms of majority dynamics this is the zero-temperature Glauber dynamics of the Ising model.

Another conjecture of \cite{ABB} says that $F_t(p)$ is non-increasing in $t$ for every $p\le1/2$. Ferudun \cite{Fer} refuted
it in October 2026 with a graph with six vertices. The note \cite{Fer} says that it does not address
Conjecture~\ref{conj:ABB}, and we found no other work on it.

\subsection{Results}

We describe a graph $G=G(w,L,H)$, see Figure~\ref{fig:graph}. Here $w$ and $L$ are even positive integers with $w\le L$, and $H$
is a connected graph of bounded degree with a distinguished vertex $y_0$. For instance, $H$ can be a single vertex. We add to
$H$ the following vertices: a vertex $x$, the \emph{crowd} $y_1,\dots,y_{2w}$, two \emph{leaders} $z$ and $z'$, the
\emph{followers} $c_1,\dots,c_w$, and leaves. The vertex $x$ is joined to $y_0,y_1,\dots,y_{2w}$ and to all followers. Every
follower is also joined to both leaders. Each of the vertices $y_1,\dots,y_{2w}$ has $L$ leaves of its own, and each of the two
leaders has $L+1$ leaves of its own. So $G$ is connected, its degrees are bounded, and
\begin{equation}\label{eq:degrees}
  \deg x=3w+1,\quad\deg c_j=3,\quad\deg y_i=L+1\ \,(1\le i\le2w),\quad\deg z=\deg z'=L+w+1.
\end{equation}
All these degrees are odd.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92,
  big/.style={circle,draw,inner sep=0pt,minimum size=19pt,font=\footnotesize},
  leaf/.style={circle,fill,inner sep=0pt,minimum size=2.6pt}]
  \node[big,fill=black!15] (x) at (0,0) {$x$};
  \node[big] (ya) at (-3,1.7) {$y_1$};
  \node[big] (yb) at (-3,0.6) {$y_2$};
  \node at (-3,-0.4) {$\vdots$};
  \node[big] (yc) at (-3,-1.5) {$y_{2w}$};
  \node[big] (ca) at (2.6,1.7) {$c_1$};
  \node[big] (cb) at (2.6,0.6) {$c_2$};
  \node at (2.6,-0.4) {$\vdots$};
  \node[big] (cc) at (2.6,-1.5) {$c_w$};
  \node[big] (za) at (5.4,1.1) {$z$};
  \node[big] (zb) at (5.4,-0.9) {$z'$};
  \node[big] (h) at (0,-1.7) {$y_0$};
  \draw[densely dashed] (0,-2.2) ellipse [x radius=1.3,y radius=0.95];
  \node at (0.85,-2.3) {$H$};
  \draw (x) -- (ya);
  \draw (x) -- (yb);
  \draw (x) -- (yc);
  \draw (x) -- (ca);
  \draw (x) -- (cb);
  \draw (x) -- (cc);
  \draw (x) -- (h);
  \draw (ca) -- (za);
  \draw (cb) -- (za);
  \draw (cc) -- (za);
  \draw (ca) -- (zb);
  \draw (cb) -- (zb);
  \draw (cc) -- (zb);
  \node[leaf] (a1) at (-4.4,2.0) {};
  \node[leaf] (a2) at (-4.4,1.7) {};
  \node[leaf] (a3) at (-4.4,1.4) {};
  \node[leaf] (b1) at (-4.4,0.9) {};
  \node[leaf] (b2) at (-4.4,0.6) {};
  \node[leaf] (b3) at (-4.4,0.3) {};
  \node[leaf] (d1) at (-4.4,-1.2) {};
  \node[leaf] (d2) at (-4.4,-1.5) {};
  \node[leaf] (d3) at (-4.4,-1.8) {};
  \node[leaf] (e1) at (6.8,1.4) {};
  \node[leaf] (e2) at (6.8,1.1) {};
  \node[leaf] (e3) at (6.8,0.8) {};
  \node[leaf] (f1) at (6.8,-0.6) {};
  \node[leaf] (f2) at (6.8,-0.9) {};
  \node[leaf] (f3) at (6.8,-1.2) {};
  \draw (ya) -- (a1);
  \draw (ya) -- (a2);
  \draw (ya) -- (a3);
  \draw (yb) -- (b1);
  \draw (yb) -- (b2);
  \draw (yb) -- (b3);
  \draw (yc) -- (d1);
  \draw (yc) -- (d2);
  \draw (yc) -- (d3);
  \draw (za) -- (e1);
  \draw (za) -- (e2);
  \draw (za) -- (e3);
  \draw (zb) -- (f1);
  \draw (zb) -- (f2);
  \draw (zb) -- (f3);
  \node[font=\footnotesize] at (-4.4,2.5) {$L$ leaves each};
  \node[font=\footnotesize] at (6.6,2.1) {$L+1$ leaves each};
\end{tikzpicture}
\caption{The graph $G(w,L,H)$. On the left the crowd, on the right the followers and the two leaders. The black dots are leaves.
The graph $H$ is arbitrary, for example the single vertex $y_0$.}\label{fig:graph}
\end{figure}

\begin{theorem}\label{thm:main}
Let $w=2\cdot10^4$ and $L=2\cdot10^6$. For all $H$ and $y_0$ as above the vertex $x$ of the graph $G(w,L,H)$ satisfies
\begin{equation}\label{eq:main}
  F_t(0.32)<0.0002\quad\text{and}\quad F_t(0.34)>0.064\qquad\text{for all }t\ge60 .
\end{equation}
Hence $F_t$ is not convex on $[0,1/2]$ for any $t\ge60$.
\end{theorem}

The last statement follows from \eqref{eq:main} because $0.34=\frac89\cdot0.32+\frac19\cdot0.5$. If $F_t$ were convex on
$[0,1/2]$, then \eqref{eq:symmetry} would give
$F_t(0.34)\le\frac89F_t(0.32)+\frac19F_t(0.5)<0.0002+0.0556=0.0558$. In terms of the median process, \eqref{eq:main} says that
$\eta_t(x)$ lies in $(0.32,0.34]$ with probability more than $0.0638$ and in $(0.34,0.5]$ with probability less than $0.436$. So
the mean value of its density is larger than $3.1$ on the first interval and smaller than $2.8$ on the second one, which is
closer to the center.

If $H$ is a single vertex, then $G(w,L,H)$ is a finite graph, with about $8\cdot10^{10}$ vertices, and all its degrees are odd.
Then there are no ties, and majority dynamics is the same process as zero-temperature Glauber dynamics. If $H$ is infinite, then
$G(w,L,H)$ is an infinite connected graph of bounded degree. So we have the following result.

\begin{corollary}\label{cor:false}
Conjecture~\ref{conj:ABB} is false for finite connected graphs and for infinite connected graphs of bounded degree. It is also
false for the version in which ties are broken with a fair coin.
\end{corollary}

Theorem~\ref{thm:main} is about large times. The next theorem shows that the conjecture does not become true if we restrict it to
small times.

\begin{theorem}\label{thm:time}
For every $t>0$ there are a finite connected graph with only odd degrees and a vertex $x$ of this graph such that $F_t$ is
not convex on $[0,1/2]$.
\end{theorem}

\subsection{The idea}\label{sec:idea}

Consider a star with center $h$ and a large number of leaves, and let $p<1/2$. The clock of $h$ rings for the first time at a
time $\tau$ that is exponentially distributed. Until then a leaf copies the initial opinion of $h$ if it rings. The share
of the leaves that have rung is about $U=1-e^{-\tau}$, and $U$ is uniformly distributed on $[0,1]$. If $h$ starts with $1$, then
the share of ones among the leaves at the time $\tau$ is about $U+(1-U)p$. So $h$ keeps the opinion $1$ if this number is
larger than $1/2$, which has the probability $1/(2(1-p))$. After that the star is frozen: the ones are in the majority, and
their number can only grow. If $h$ starts with $0$, it almost certainly keeps this opinion, because the ones are never in the
majority. So in the end $h$ has the opinion $1$ with a probability close to
\begin{equation}\label{eq:q}
  q(p)=\frac p{2(1-p)}.
\end{equation}
This function is convex. What matters is that $q(p)<1/4$ for $p<1/3$ and $q(p)>1/4$ for $p>1/3$.

In the graph $G(w,L,H)$ the crowd and the leaders are centers of large stars, and their other neighbors have almost no influence on
them. If both leaders end with the opinion $1$, then all followers take this opinion, whatever $x$ does. The vertex $x$ has
$3w+1$ neighbors. It gets $w$ ones from the followers and needs about $w/2$ more from the $2w$ vertices of the crowd, which is a
quarter of the crowd. By the law of large numbers the crowd has that many ones if $p>1/3$, and it does not if $p<1/3$. So for
large $w$ and much larger $L$ and $t$ the function $F_t$ is close to $0$ for $p<1/3$, and at least about $q(p)^2>1/16$ for
$1/3<p<1/2$. A convex function cannot make such a jump. In the median process this means that the opinion of $x$ ends close to
$1/3$ with a probability of at least about $1/16$. In Lehner's example one voter has the weight $5$ and six voters have the weight
$1$. Our graph brings about a similar vote: the followers give the weight $w$ to the leaders.

For Theorem~\ref{thm:time} we use a crowd that is much larger than the number of followers, and densities $p$ close to $1/2$.
Then the jump is replaced by a steep piece of $F_t$ that is strictly concave.

Section~\ref{sec:stars} is about stars. We prove Theorem~\ref{thm:main} in Section~\ref{sec:explicit} and
Theorem~\ref{thm:time} in Section~\ref{sec:time}. Section~\ref{sec:programs} describes two programs that check formulas and
numbers of the paper, and Section~\ref{sec:open} contains open questions.

\section{Stars}\label{sec:stars}

\subsection{A star with a threshold}

Let $m$ and $T$ be integers with $1\le T\le m$, and let $0<p<1$. We consider a star with center $h$ and $m$ leaves and the
following dynamics. The clocks and the initial opinions are as in majority dynamics with density $p$. When a leaf rings, it copies
the opinion of $h$. When $h$ rings, it takes the opinion $1$ if at least $T$ leaves have the opinion $1$, and the opinion $0$
otherwise. We call this the star with threshold $T$.

\begin{lemma}\label{lem:star}
Let $u(m,T,p)$ be the probability that $h$ has the opinion $1$ after its first ring, and let $k$ be a random variable that has the
binomial distribution with parameters $m$ and $p$.
\begin{enumerate}
\item[(a)] After its first ring $h$ never changes its opinion.
\item[(b)] We have
\[
  u(m,T,p)=p\,\EE\Bigl[\min\Bigl(1,\frac{m+1-T}{m+1-k}\Bigr)\Bigr]
  +(1-p)\,\EE\Bigl[\max\Bigl(0,\frac{k+1-T}{k+1}\Bigr)\Bigr].
\]
\item[(c)] If $p<1/2$, then
\[
  \Bigl|u(m,T,p)-\frac p{1-p}\cdot\frac{m+1-T}{m+1}\Bigr|\le(m+1)\,\PP[k\ge T].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that $h$ takes the opinion $1$ at its first ring. Then at least $T$ leaves have the opinion $1$. As long as $h$
has the opinion $1$, no leaf changes from $1$ to $0$. So at its next ring $h$ again finds at least $T$ ones, and so on. If $h$ takes
the opinion $0$, then fewer than $T$ leaves have the opinion $1$, and their number cannot grow as long as $h$ has the opinion $0$.

(b) Let $k$ be the number of leaves that start with the opinion $1$. First let $h$ start with $1$. Until the first ring of $h$, a
ringing leaf takes the opinion $1$. If $k\ge T$, then $h$ keeps the opinion $1$. If $k<T$, then $h$ keeps it if and only if at
least $T-k$ of the $m-k$ leaves that start with $0$ ring before $h$. The first rings of these leaves and of $h$ come in a random
order in which $h$ has a uniformly distributed position among the $m-k+1$ positions. The position has to be at least $T-k+1$, and
this has the probability $(m+1-T)/(m+1-k)$. Now let $h$ start with $0$. Until the first ring of $h$, a ringing leaf takes the
opinion $0$. So $h$ changes to $1$ if and only if $k\ge T$ and at most $k-T$ of the $k$ leaves that start with $1$ ring before $h$.
In the same way we see that for $k\ge T$ this has the probability $(k+1-T)/(k+1)$.

(c) Since $\binom mk/(m+1-k)=\binom{m+1}k/(m+1)$, we have
\[
  \EE\Bigl[\frac1{m+1-k}\Bigr]=\frac1{(m+1)(1-p)}\sum_{k=0}^m\binom{m+1}kp^k(1-p)^{m+1-k}=\frac{1-p^{m+1}}{(m+1)(1-p)} .
\]
Let $A=(m+1-T)/(m+1-k)$ and $r=\frac p{1-p}\cdot\frac{m+1-T}{m+1}$, so that $p\,\EE[A]=r(1-p^{m+1})$. Because of
$\min(1,A)\le A$, and because the second term in (b) is at most $\PP[k\ge T]$, we get $u(m,T,p)\le r+\PP[k\ge T]$. On the other
hand, $A\le m$ always, and $A>1$ only if $k>T$. Therefore $\EE[\min(1,A)]\ge\EE[A]-m\,\PP[k\ge T]$, and
$u(m,T,p)\ge r-rp^{m+1}-m\,\PP[k\ge T]$. Here $r<1$ since $p<1/2$, and $p^{m+1}\le p^m=\PP[k=m]\le\PP[k\ge T]$.
\end{proof}

If $p<1/2$ is fixed, $m$ tends to infinity and $T/m$ tends to $1/2$, then $\PP[k\ge T]$ tends to $0$ exponentially fast, and
$u(m,T,p)$ tends to the number $q(p)$ from \eqref{eq:q}.

\subsection{Stars in a graph}

\begin{lemma}\label{lem:compare}
Let $h$ be a vertex of odd degree $m+b$ in a graph of bounded degree, and let $m$ of its neighbors be leaves of the graph. Let
$T=(m+b+1)/2$ and suppose that $b<T\le m$. Together with majority dynamics on the graph we consider the star formed by $h$ and the
$m$ leaves, with the same clocks and the same initial opinions, once with the threshold $T$ and once with the threshold $T-b$. At all
times the opinion of every vertex of the star in the graph is at least its opinion in the star with threshold $T$ and at most
its opinion in the star with threshold $T-b$.
\end{lemma}

\begin{proof}
We go through the rings of $h$ and of the $m$ leaves in the order of time. At time $0$ the claim holds. If a leaf rings, it copies
$h$ in all three processes, and the claim remains true. When $h$ rings in the graph, it takes the opinion $1$ if and only if at
least $T$ of its $m+b$ neighbors have the opinion $1$. This is the case if at least $T$ of the leaves have the opinion $1$, and
if it is the case, then at least $T-b$ of the leaves have the opinion $1$. By the claim for the leaves just before the ring, $h$
takes the opinion $1$ in the graph if it does so in the star with threshold $T$, and it takes the opinion $1$ in the star with
threshold $T-b$ if it does so in the graph.
\end{proof}

We call the two stars of Lemma~\ref{lem:compare} the \emph{lower star} and the \emph{upper star} of $h$. The point is that they do
not depend on the other $b$ neighbors of $h$.

\section{The explicit graph}\label{sec:explicit}

\begin{lemma}\label{lem:bounds}
Let $x$ be the vertex $x$ of $G(w,L,H)$, let $0<p<1/2$ and $t>0$, and put $\eps=(3w+3)e^{-t/3}$ and
\[
  a=u(L,\tfrac L2,p),\qquad b=u(L,\tfrac L2+1,p),\qquad c=u(L+1,\tfrac{L+w}2+1,p).
\]
Let $Y_a$ and $Y_b$ be random variables with the binomial distributions with parameters $2w$ and $a$, and $2w$ and $b$. Then
\begin{equation}\label{eq:bounds}
  F_t(p)\le\PP[Y_a\ge\tfrac w2]+\eps\qquad\text{and}\qquad F_t(p)\ge c^2\,\PP[Y_b\ge\tfrac w2+1]-\eps .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:degrees} we can apply Lemma~\ref{lem:compare} to every $y_i$ with $1\le i\le2w$, with $m=L$ and $b=1$, and to the
leaders, with $m=L+1$ and $b=w$. The lower and the upper star of $y_i$ have the thresholds $L/2+1$ and $L/2$. The lower star of a
leader has the threshold $(L+w)/2+1$. The stars of different vertices have no vertex in common, so they are independent.
The vertex $x$ takes the opinion $1$ at a ring if and only if at least $\frac{3w}2+1$ of its $3w+1$ neighbors have it.

For the first inequality let $Y$ be the number of $i\in\{1,\dots,2w\}$ such that $y_i$ has the opinion $1$ after its first ring in its
upper star. This number has the distribution of $Y_a$. Suppose that $Y<w/2$, that each of $y_1,\dots,y_{2w}$ rings in the time
interval $(0,t/3]$, and that $x$ rings in $(t/3,t]$. By Lemma~\ref{lem:star}(a) and Lemma~\ref{lem:compare}, at most $Y$ of the vertices
$y_1,\dots,y_{2w}$ have the opinion $1$ at any time after $t/3$. So after the time $t/3$ at most $Y+1+w\le\frac{3w}2$ neighbors of $x$
have the opinion $1$, and $x$ takes the opinion $0$ at every ring. Hence $x$ has the opinion $0$ at time $t$. The probability that
one of the clocks does not ring in its interval is at most $2we^{-t/3}+e^{-2t/3}\le\eps$.

For the second inequality let $Y'$ be the number of $i\in\{1,\dots,2w\}$ such that $y_i$ has the opinion $1$ after its first ring in
its lower star. This number has the distribution of $Y_b$. Suppose that $Y'\ge\frac w2+1$, and that both leaders have the opinion $1$
after their first rings in their lower stars. These events are independent and have together the probability
$c^2\,\PP[Y_b\ge\frac w2+1]$. Suppose also that $y_1,\dots,y_{2w},z,z'$ ring in $(0,t/3]$, that $c_1,\dots,c_w$ ring in $(t/3,2t/3]$, and
that $x$ rings in $(2t/3,t]$. By Lemma~\ref{lem:star}(a) and Lemma~\ref{lem:compare}, both leaders and at least $Y'$ of the vertices
$y_1,\dots,y_{2w}$ have the opinion $1$ at all times after $t/3$. So after the time $t/3$ a follower has two neighbors with the opinion
$1$ among its three neighbors, and it takes the opinion $1$ whenever it rings. After the time $2t/3$ all followers have the opinion $1$.
Then at least $w+Y'\ge\frac{3w}2+1$ neighbors of $x$ have the opinion $1$, and $x$ takes it at every ring. Hence $x$ has the opinion
$1$ at time $t$. The probability that one of the clocks does not ring in its interval is at most
$(2w+2)e^{-t/3}+we^{-t/3}+e^{-t/3}=\eps$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $w=2\cdot10^4$ and $L=2\cdot10^6$. We use the inequality of Hoeffding \cite{Hoeffding}: if $Y$ has a binomial distribution with $n$
trials and mean $\mu$, then $\PP[Y\ge\mu+s]$ and $\PP[Y\le\mu-s]$ are at most $\exp(-2s^2/n)$ for every $s\ge0$.

Let $p$ be $0.32$ or $0.34$. In Lemma~\ref{lem:star}(c) we need $\PP[k\ge T]$ for $m\in\{L,L+1\}$ and $T\ge L/2$. Here
$T-pm\ge0.159\,L$, and Hoeffding's inequality shows that the right side in Lemma~\ref{lem:star}(c) is less than $10^{-1000}$. So up to
an error of less than $10^{-1000}$ the numbers $a$, $b$ and $c$ of Lemma~\ref{lem:bounds} are equal to
\begin{equation}\label{eq:abc}
  \frac p{1-p}\cdot\frac{L/2+1}{L+1},\qquad\frac p{1-p}\cdot\frac{L/2}{L+1},\qquad
  \frac p{1-p}\cdot\frac{(L-w)/2+1}{L+2}.
\end{equation}

For $p=0.32$ we get $a<0.2353$, so $Y_a$ has a mean less than $9412$, and
\[
  \PP[Y_a\ge\tfrac w2]\le\exp\Bigl(-\frac{2\cdot588^2}{40000}\Bigr)<10^{-7}.
\]
For $p=0.34$ we get $b>0.2575$ and $c>0.255$, so $Y_b$ has a mean larger than $10300$, and
\[
  \PP[Y_b\le\tfrac w2]\le\exp\Bigl(-\frac{2\cdot300^2}{40000}\Bigr)=e^{-4.5}<0.0112 .
\]
For $t\ge60$ we have $\eps\le60003\,e^{-20}<0.00013$. So Lemma~\ref{lem:bounds} gives $F_t(0.32)<10^{-7}+0.00013<0.0002$ and
$F_t(0.34)>0.255^2\cdot0.9888-0.00013>0.064$. We have seen after Theorem~\ref{thm:main} that then $F_t$ is not convex.
\end{proof}

The numbers are chosen for a short proof, and smaller ones are possible. The place of the jump can be moved. If the crowd has $n$
vertices and there are $w<n$ followers, then $x$ needs a share of about $\theta=\frac12(1-\frac wn)$ of the crowd, and there is a jump of
height at least about $\theta^2$ at the density $p=2\theta/(1+2\theta)$ with $q(p)=\theta$. This can be any number in $(0,1/2)$.

\section{Every positive time}\label{sec:time}

For the proof of Theorem~\ref{thm:time} we change the proportions of the graph and take more leaders. Let $n$, $w$, $\ell$ and $L$ be
positive integers such that $n$ and $L$ are even and $w$ is odd. The vertex $x$ is joined to the crowd $y_1,\dots,y_n$ and to the
followers $c_1,\dots,c_w$. Every follower is also joined to each of the $2\ell$ leaders $z_1,\dots,z_{2\ell}$, and every $y_i$ and every
$z_i$ has $L$ leaves of its own. This is a finite connected graph with the degrees $n+w$, $2\ell+1$, $L+1$, $L+w$ and $1$, which are all
odd. We fix $t>0$ and put $E=e^{-t}$ and $\alpha=w/n$.

\begin{proposition}\label{prop:limit}
Let $0\le d<\frac14$. If we choose first $\ell$ large, then $\alpha=w/n$ small, then $n$ large and then $L$ large, the number
$F_t(\frac12-\alpha d)$ is as close as we like to
\begin{equation}\label{eq:Phi}
  \Phi(d)=\frac E2+\frac12\max\Bigl(0,\,1-\frac E{1-4d}\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
For $d=0$ both numbers are $\frac12$ by \eqref{eq:symmetry}. Let $d>0$, $\delta=\alpha d$ and $p=\frac12-\delta$. In every step of the
proof we neglect events whose probability is as small as we like if the parameters are chosen in the order above.

\emph{Crowd and leaders.} Let $h$ be one of the vertices $y_i$ or $z_i$. We keep everything fixed except $L$ and let $L$ tend to infinity.
Let $s$ be the time of the first ring of $h$. In the lower and in the upper star of $h$ the leaves copy the initial opinion of $h$
until then. So at the time $s$ each leaf has the opinion $1$ with probability $1-(1-p)e^{-s}$ if $h$ starts with $1$, and with
probability $pe^{-s}<\frac12$ if $h$ starts with $0$, independently of the other leaves. The thresholds of the two stars are
$\frac L2+O(1)$. By the law of large numbers and Lemma~\ref{lem:star}(a) the following holds with a probability that tends to $1$. If
$h$ starts with $0$, it never changes its opinion. If $h$ starts with $1$, it changes its opinion if and only if $s<\tau$, where
$(1-p)e^{-\tau}=\frac12$, that is, $\tau=\log(1+2\delta)\le2\delta$. This is true in both stars, and then by
Lemma~\ref{lem:compare} also in the graph. We neglect the event that it fails for one of the $n+2\ell$ vertices $h$. So at every time
$s\ge\tau$ a vertex of the crowd has the opinion $1$ if and only if it starts with $1$ and does not ring before $\tau$. These events are
independent for the $n$ vertices, and each has the probability
\[
  pe^{-\tau}=\frac p{2(1-p)}=\frac12-\frac{2\delta}{1+2\delta}=\frac12-2\delta+\rho,\qquad0\le\rho\le4\delta^2 .
\]

\emph{Followers.} We neglect the event that a leader rings before the time $\tau$ or that exactly $\ell$ leaders start with the opinion
$1$. Its probability is at most $2\ell\tau+\binom{2\ell}\ell4^{-\ell}$, because $p(1-p)\le\frac14$, and this is small if $\ell$ is large
and then $\alpha$ is small. In all other cases the leaders never change their opinions, and at least $\ell+1$ of them have the
same opinion $M$. So a follower takes the opinion $M$ at every ring, whatever the opinion of $x$ is. At the time $s$ a follower has the
opinion $1$ with probability $pe^{-s}+(1-e^{-s})M$ if $M$ is given, and the followers are independent. The probability of $M=1$ is close
to $\frac12$, since $p$ is close to $\frac12$.

\emph{The vertex $x$.} Let $x$ ring at a time $s\in[\tau,t]$, and let $R$ be the number of neighbors of $x$ that have the opinion $1$ at
this time. If $M$ is given, then $R$ is a sum of $n+w$ independent random variables with values in $\{0,1\}$. Since $n=w/\alpha$ and
$\delta=\alpha d$, the mean of $R$ is
\begin{align*}
  &n\Bigl(\frac12-2\delta+\rho\Bigr)+w\Bigl(\bigl(\tfrac12-\delta\bigr)e^{-s}+(1-e^{-s})M\Bigr)\\
  &\qquad=\frac{n+w}2+w\Bigl((1-e^{-s})\bigl(M-\tfrac12\bigr)-2d+\rho'\Bigr),\qquad|\rho'|\le4\alpha d^2+\alpha d .
\end{align*}
The variance of $R$ is at most $n+w$. So for a fixed $\alpha$ and large $n$ the difference between $R$ and its mean is small compared to
$w=\alpha n$, except for an event that we neglect. The vertex $x$ takes the opinion $1$ if and only if $R>\frac{n+w}2$. If $M=0$, it
takes the opinion $0$. If $M=1$, it takes the opinion $1$ if $1-e^{-s}>4d$, and the opinion $0$ if $1-e^{-s}<4d$. This is true for
all $s$ outside a short interval around the solution of $1-e^{-s}=4d$, and we neglect the event that the last ring of $x$ before $t$ comes
in this interval or before $\tau$.

\emph{Conclusion.} With probability $E$ the vertex $x$ does not ring until the time $t$. Then it has its initial opinion, which is $1$ with
probability $p$. Otherwise the last ring of $x$ before $t$ comes at a time $s$ with the density $e^{-(t-s)}$ on $(0,t)$, and it is
independent of $M$. So $F_t(p)$ is as close as we like to
\[
  \frac E2+\frac12\int_0^te^{-(t-s)}\,\mathbf 1[1-e^{-s}>4d]\,ds .
\]
If $1-4d\le E$, then the integral is $0$. Otherwise it runs from $s_0$ to $t$, where $e^{-s_0}=1-4d$, and its value is
$1-e^{-(t-s_0)}=1-E/(1-4d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:time}]
Let $d_2=(1-E)/4$ and $d_1=d_2/2$. Then $1-4d_2=E$ and $1-4d_1=\frac{1+E}2$, so $\Phi(0)=\frac12$, $\Phi(d_2)=\frac E2$ and
\[
  \Phi(d_1)-\frac{\Phi(0)+\Phi(d_2)}2=\frac E2+\frac12\cdot\frac{1-E}{1+E}-\frac{1+E}4=\frac{(1-E)^2}{4(1+E)}>0 .
\]
By Proposition~\ref{prop:limit} there is a graph for which $F_t(\frac12-\alpha d)$ differs from $\Phi(d)$ by less than half of this
number, for $d=d_1$ and for $d=d_2$. Since $F_t(\frac12)=\frac12=\Phi(0)$, the value of $F_t$ at $\frac12-\alpha d_1$ is then larger than
the mean of its values at $\frac12$ and at $\frac12-\alpha d_2$. The first of these three points is the midpoint of the other two. So
$F_t$ is not convex on $[0,1/2]$.
\end{proof}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files, together with a data file. They are written in Python, need no other packages, and
run for less than a minute each. No proof depends on them.

The program \file{verify.py} uses only whole numbers and fractions. It checks Proposition~\ref{prop:relation} on random graphs. For
stars with at most $6$ leaves it computes the probability $u(m,T,p)$ from the definition of majority dynamics, by going through all
configurations, and compares it with Lemma~\ref{lem:star}(b). It tests Lemma~\ref{lem:star}(c) for at most $40$ leaves and
Lemma~\ref{lem:compare} in random runs. For the graph $G(2,2,H)$ with a single vertex as $H$, which has $24$ vertices, it computes the
limit of $F_t(p)$ for $t\to\infty$ exactly, as a polynomial in $p$, and checks the bounds of Lemma~\ref{lem:bounds} for it. It repeats the
computations in the proofs of Theorem~\ref{thm:main} and Theorem~\ref{thm:time}. Finally, it goes through all $995$ connected graphs with
$2$ to $7$ vertices and shows that for all their vertices the limit of $F_t$ for $t\to\infty$ is convex on $[0,1/2]$.

The program \file{second\_check.py} shares no code with the first one. It uses floating-point numbers and simulations. It solves the star
of Lemma~\ref{lem:star} in another way, compares the exact limit for $G(2,2,H)$ with a simulation of the median process, follows the
proof of Lemma~\ref{lem:bounds} in simulated runs on small graphs, adds up the binomial distributions in the proof of
Theorem~\ref{thm:main} instead of estimating them, and tests the statements about single stars and about $\Phi$ in the proof of
Proposition~\ref{prop:limit}.

\section{Open questions}\label{sec:open}

\emph{Vertex-transitive graphs.} The two cases in which the conjecture is proved, complete graphs and the integers, are
vertex-transitive. Our graphs are very far from that: they have a special vertex $x$ and degrees between $1$ and more than two million.
Is Conjecture~\ref{conj:ABB} true for vertex-transitive graphs, for example for the lattices $\mathbb Z^d$ with $d\ge2$ and for regular trees?

\emph{Small degrees.} We need large degrees twice, for the stars and for the law of large numbers in the crowd. Is the conjecture true
for graphs in which all degrees are at most $3$, or for regular graphs?

\emph{Small graphs.} What is the smallest number of vertices of a counterexample? By the computation in Section~\ref{sec:programs} no
connected graph with at most $7$ vertices is a counterexample in the limit $t\to\infty$.
On the other hand, a simulation suggests that much smaller graphs than that of Theorem~\ref{thm:main} are counterexamples. We took
$800$ vertices $y_i$ with $30$ leaves each, $161$ followers, and two leaders with $1932$ leaves each. This graph has $28828$ vertices. At
the time $t=6$ we found $F_t(0.44)\approx0.093$ and $F_t(0.47)\approx0.336$ in $60000$ runs each, with standard errors of at most
$0.002$, while convexity would give $F_t(0.47)\le\frac12(F_t(0.44)+\frac12)\approx0.296$. The command
\texttt{python3 second\_check.py simulate} repeats this with fewer runs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}